\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[margin=30mm,top=28mm,bottom=29mm,headheight=14pt,headsep=14pt]{geometry}
\usepackage{tikz,needspace}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Gradient blow-up with bounded amplitude in a symmetric hyperbolic system with constant characteristic speeds},pdfauthor={Xiangzhi Cao}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\ii}{\mathrm i}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\topic}[1]{\par\medskip\needspace{4\baselineskip}\noindent\textit{#1.}\enspace}
\title[Gradient blow-up at constant characteristic speeds]{Gradient blow-up with bounded amplitude in a symmetric hyperbolic system with constant characteristic speeds}
\author{Xiangzhi Cao}
\thanks{Nanjing Xiaozhuang University. E-mail\enspace
\href{mailto:aaa7756kijlp@163.com}{\texttt{aaa7756kijlp@163.com}}.}
\date{}
\begin{document}
\begin{abstract}
For a symmetric hyperbolic system on the line with speeds $-1,1,2$
we construct a bounded solution whose spatial derivative blows up in
finite time. This answers a question of Li in the negative. The initial
data are smooth and compactly supported. At the unique singular point
the cluster set is a closed annulus. Every conservation law defined
near this entire annulus has constant density on it. We also prove
that three unknowns are necessary for such blow-up when the system
is strictly hyperbolic with constant speeds on the full Euclidean
state space.
\end{abstract}
\maketitle

\section{The question}

Consider the Cauchy problem on the line
\begin{equation}\label{cauchy}
 U_t+A(U)U_x=0,\qquad U(0,x)=U_0(x).
\end{equation}
Suppose the eigenvalues of $A$ are distinct real constants. The
characteristics of each family are then parallel straight lines.
Li \cite[\S4, (4.13)--(4.15)]{Li} asks the following question.
Fix $0<T_0<\infty$ and assume $U_0$ and $U'_0$ bounded and continuous.
If $U$ is bounded on $[0,T]\times\R$ uniformly for $T<T_0$, is the
same true of $U_x$?

We call a $C^1$ solution classical. Norms $\|\cdot\|_p$ are taken in
$x$, with the Euclidean norm in the range. The notation $f\asymp g$
means that $f/g$ stays between two positive constants.

\begin{theorem}\label{main}
There exist a smooth map $A\colon\R^3\to\Sym_3(\R)$, constant
outside a compact set, and $U_0\in C^\infty_c(\R,\R^3)$ such that
\[
 \spec A(u)=\{-1,1,2\}\qquad(u\in\R^3)
\]
and the unique classical solution of \eqref{cauchy} has maximal
forward lifetime $1$. It is smooth and bounded on $[0,1)\times\R$,
with $\supp U(t,\cdot)\subset[-4,4]$. It extends smoothly through
every point of $t=1$ except $(1,0)$, where $U(t,0)$ has no limit.
As $t\uparrow1$,
\begin{equation}\label{rates}
 \|U_x(t)\|_1\asymp\log\frac1{1-t},\qquad
 \|U_x(t)\|_p\asymp(1-t)^{1/p-1}\quad(1<p\le\infty),
\end{equation}
where $1/\infty=0$. The constants may depend on $p$.
\end{theorem}

\topic{The construction}
Write $s=1-t$. Near the singular point the solution will be a translate of
\begin{equation}\label{idea}
 W\bigl(\delta\log|s+\ii x|,\delta\arg(s+\ii x)\bigr).
\end{equation}
Here $W$ is conformal and periodic in its first argument. Periodicity
keeps the image in a compact annulus as the logarithm tends to $-\infty$.
Conformality makes the two partial derivatives in $s,x$ orthogonal
and of equal length. The reflection interchanging them depends only
on the value of \eqref{idea}. This gives the equation on the annulus.
To extend the matrix to the whole state space with a third eigenvalue,
we shall twist the annulus once.

\topic{Linear degeneracy}
A field of speed $\lambda$ is linearly degenerate if $D\lambda$
vanishes on its eigenspace. Constant speeds have this property.
Li and Liu \cite{LL} studied the role of the eigenvectors in the
formation of singularities. For more than two unknowns, Qu
\cite{QuPeriod} gave examples of finite-time breakdown for arbitrarily
small smooth periodic data.

Theorem~\ref{main} disproves Conjectures~1 and~2 of Qu
\cite[pp.~2067--2068]{Qu} for quasilinear systems, already with zero
source. For the first, the amplitude stays bounded up to the maximal
time. For the second, take $T_0=1$ and keep the datum fixed. By the
support bound and H\"older's inequality,
\[
 \inf_{1\le p\le\infty}\|U_x(t)\|_p
 \ \ge\ \tfrac18\|U_x(t)\|_1\ \longrightarrow\ \infty .
\]
Thus no exponent gives the required uniform bound. Such a bound is
a hypothesis in \cite[Theorem~1]{Qu}. The example realizes
alternative~(ii) of \cite[Theorem~2]{Qu} with (i) false.

The corresponding question for one-dimensional conservation laws
\cite[\S5]{Li} is separate. We prove in \S\ref{conservation} that
the example admits no change to conservation variables on a
neighborhood of its full set of limiting values. For the
multidimensional problem see Gao, Lu, Tao and Yin \cite{GLTY},
who consider Chaplygin gases in three space dimensions.

\section{The logarithm and the two characteristic families}\label{profile}

Put $\T=\R/2\pi\mathbb Z$. Suppose for the moment that
$W\colon\T\times[-2a,2a]\to\R^3$ is a smooth embedding, $a>0$, and
\begin{equation}\label{iso}
 W_p\cdot W_q=0,\qquad |W_p|=|W_q|=h,\qquad
 \tfrac12<h<2,\qquad h(p,0)=1 .
\end{equation}
Let $E_1=W_p/h$, $E_2=W_q/h$ and $F=[E_1,E_2,E_1\times E_2]$.
Choose $\delta>0$ with $\delta\pi/2<a$. We use a sector slightly
larger than the right half-plane,
\[
 \Sigma=\{r e^{\ii\theta}:r>0,\ |\theta|<\theta_0\},\qquad
 \pi/2<\theta_0<\min(\pi,a/\delta).
\]
For $z=s+\ii x=r e^{\ii\theta}\in\Sigma$ put
\[
 p=\delta\log r\bmod 2\pi,\qquad q=\delta\theta,\qquad
 \Phi(s,x)=W(p,q).
\]
The period of $W$ gives a dilation symmetry,
\begin{equation}\label{dilation}
 \Phi(\rho s,\rho x)=\Phi(s,x),\qquad \rho=e^{-2\pi/\delta}.
\end{equation}
The image of the punctured closed right half-plane is precisely
\begin{equation}\label{annulus}
 \mathcal S=W\bigl(\T\times[-\delta\pi/2,\delta\pi/2]\bigr).
\end{equation}
Indeed, a ray of angle $\theta$ runs through the entire circle
$q=\delta\theta$ in each interval of radii $[\rho r,r]$ (Figure~\ref{rays}).

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\definecolor{ink}{RGB}{22,79,100}
\draw[->,thin] (0,-1.26)--(0,1.38) node[left] {$x$};
\draw[->,thin] (0,0)--(2.53,0) node[below] {$s$};
\draw[gray!65,thin] (0,-1.09) arc[start angle=-90,end angle=90,radius=1.09];
\foreach \ang in {-30,0,30}{
\draw[ink,thick,->] (\ang:2.08)--(\ang:.55);
}
\draw[fill=white] (0,0) circle[radius=.048];
\node[below left] at (0,0) {$0$};
\node[above] at (1.55,1.00) {$\theta=\pi/6$};
\node[below] at (1.55,-1.00) {$\theta=-\pi/6$};
\draw[->] (3.1,0)--node[above] {$\delta\log z$} (5.03,0);
\begin{scope}[xshift=5.84cm]
\fill[ink!4] (0,-1.14) rectangle (4.14,1.14);
\draw[thin] (0,-1.14) rectangle (4.14,1.14);
\foreach \y in {-.38,0,.38}{
\draw[ink,thick] (0,\y)--(4.14,\y);
\draw[ink,thick,->] (2.6,\y)--(1.86,\y);
}
\foreach \x in {0,4.14}{
\draw[thin,->] (\x,.53)--(\x,.94);
\draw[thin,->] (\x,-.94)--(\x,-.53);
}
\node[below] at (0,-1.14) {$0$};
\node[below] at (4.14,-1.14) {$2\pi$};
\node[below] at (2.07,-1.14) {$p$};
\node[right] at (4.19,1.14) {$q=\delta\pi/2$};
\node[right] at (4.19,-1.14) {$q=-\delta\pi/2$};
\end{scope}
\end{tikzpicture}
\caption{Three rays in the half-plane. Identify the vertical sides
of the rectangle. As the radius decreases from $r$ to $\rho r$, the
image makes one turn to the left.}
\label{rays}
\end{figure}

Differentiation gives
\begin{equation}\label{partials}
 \Phi_s=\frac{\delta h}{r}(\cos\theta\,E_1-\sin\theta\,E_2),\qquad
 \Phi_x=\frac{\delta h}{r}(\sin\theta\,E_1+\cos\theta\,E_2).
\end{equation}
On $|q|\le a$ define
\begin{equation}\label{reflection}
 A_*(W(p,q))=F(p,q)M(q/\delta)F(p,q)^t,\qquad
 M(\theta)=
 \begin{pmatrix}
  \sin2\theta&\cos2\theta&0\\
  \cos2\theta&-\sin2\theta&0\\
  0&0&2
 \end{pmatrix}.
\end{equation}
This is single-valued since $W$ is an embedding and $F$ is periodic.
The tangent block interchanges the two vectors in \eqref{partials}.
In particular $A_*(\Phi)\Phi_x=\Phi_s$.

Set
\[
 Z(\alpha,\beta)=\tfrac12(\alpha+\beta)+\tfrac{\ii}{2}(\alpha-\beta),
 \qquad P(\alpha,\beta)=\Phi(\Re Z,\Im Z)\quad(Z\in\Sigma).
\]

\begin{lemma}\label{char}
The partial derivatives $P_1,P_2$ are orthogonal and satisfy
\[
 A_*(P)P_1=P_1,\qquad A_*(P)P_2=-P_2,\qquad
 |P_1|=|P_2|=\frac{\delta h}{\sqrt2\,|Z|}.
\]
For any two $C^1$ functions $f,g$ of one real variable,
\begin{equation}\label{free}
 V(t,x)=P\bigl(f(1-t+x),g(1-t-x)\bigr)
\end{equation}
satisfies $V_t+A_*(V)V_x=0$ wherever the right side is defined.
\end{lemma}

\begin{proof}
The vectors $2P_1=\Phi_s+\Phi_x$ and $2P_2=\Phi_s-\Phi_x$
are respectively fixed and negated by the reflection. Their scalar
products follow from \eqref{partials}. In the equation for $V$ the
coefficients of $f'$ and $g'$ vanish separately.
\end{proof}

\section{Extending the reflection}\label{extend}

Why twist the annulus? Along its middle circle
the eigenframe of \eqref{reflection} is $F(p,0)Q$ for a fixed
$Q\in\SO(3)$ diagonalizing $M(0)$. A smooth symmetric extension
with simple spectrum on $\R^3$ would have a global oriented
orthonormal eigenframe, since each eigenline bundle on $\R^3$ is
trivial. On the circle the two ordered frames could differ only
by constant signs. Thus the loop $F(p,0)$ must be null-homotopic.
For the flat annulus $W(p,q)=e^q(\cos p,\sin p,0)$ this loop is a
single full rotation, the nonzero element of $\pi_1(\SO(3))$.

\begin{lemma}\label{frame}
For some $a>0$ there is an embedding as in \eqref{iso} such that
\begin{equation}\label{middle}
 W(p,0)=c(p)=(\cos p,\sin p,0),\qquad W_{pp}+W_{qq}=0 .
\end{equation}
Its frame is smoothly homotopic to a constant in $\SO(3)$.
For every $\delta>0$ with $\delta\pi/2<a$, the field
\eqref{reflection} extends to a smooth symmetric field on $\R^3$,
constant off a compact set, with spectrum $\{-1,1,2\}$ everywhere.
\end{lemma}

\begin{proof}
Let $e_1,e_2,e_3$ be the standard basis. Prescribe the transverse
tangent on the circle to be
\[
 B(p)=\cos p\,e_3+\sin p\,c(p).
\]
This makes one turn in the normal plane of the circle relative to
the frame $(e_3,c(p))$. We use the Bj\"orling integral for circular
data (cf.~\cite[\S2]{MW}). Extend $c,B$ to entire functions and put
\[
 \Psi(w)=c(w)-\ii\int_0^w B(\zeta)\,d\zeta,\qquad
 W(p,q)=\Re\Psi(p+\ii q).
\]
Since $\int_0^{2\pi}B(p)\,dp=\pi e_2$, we have
$\Psi(w+2\pi)-\Psi(w)=-\ii\pi e_2$. Hence $W$ is periodic and
satisfies \eqref{middle}. On the real axis $c'$ and $B$ are
orthonormal. With the complex bilinear scalar product this gives
$\Psi'\cdot\Psi'=0$ there, hence everywhere. As
$\Psi'=W_p-\ii W_q$, the coordinates are conformal wherever
$W_p\ne0$. On $q=0$ we have $(W_p,W_q)=(c',B)$.

\smallskip
Put $N(p)=c'(p)\times B(p)=\cos p\,c(p)-\sin p\,e_3$ and consider
\[
 X(p,q,y)=W(p,q)+yN(p).
\]
At $(p,0,0)$ its differential is $F(p,0)$. For $a>0$ small,
$X$ is a diffeomorphism from $\T\times(-3a,3a)^2$ onto an open set
$\Omega$. Indeed, compactness gives invertibility of the differential
in a uniform neighborhood. If injectivity failed in every such
neighborhood, two sequences of distinct preimages of the same
points would, after passage to subsequences, tend to points on the
middle circle. These points coincide since $c$ is injective on $\T$,
contrary to local injectivity. Shrinking $a$ gives $\tfrac12<h<2$
for $|q|<3a$. Restriction to $y=0$, $|q|\le2a$ gives the required
embedding.

\smallskip
It remains to contract the frame. Denote by $R_v(p)$ the rotation
through $p$ about the oriented unit vector $v$. Let $F_0=[e_2,e_3,e_1]$.
The prescribed tangent gives
\[
 F(p,0)=R_{e_3}(p)F_0 R_{e_1}(p).
\]
For $0\le\tau\le1$ put
\[
 v_\tau=\sin(\pi\tau/2)e_3-\cos(\pi\tau/2)e_2,\qquad
 H_\tau(p,q)=R_{v_\tau}(p)R_{e_3}(-p)F(p,\tau q).
\]
Then $H_1=F$ and $H_0=F_0$, since $F_0 e_1=e_2$ and hence
$R_{-e_2}(p)F_0R_{e_1}(p)=F_0$. All these maps are periodic in $p$.

\smallskip
Choose $\chi\in C^\infty_c(\Omega,[0,1])$ equal to $1$ near
$\{W(p,q):|q|\le a\}$. At $u=X(p,q,y)$ put $\tau=\chi(u)$ and set
\begin{equation}\label{extension}
 A_*(u)=H_\tau(p,q)M(\tau q/\delta)H_\tau(p,q)^t .
\end{equation}
Outside $\supp\chi$ this is $F_0M(0)F_0^t$, so we give it the same
value off $\Omega$. It agrees with \eqref{reflection} on $|q|\le a$.
Orthogonal conjugation preserves the spectrum, and $M(\theta)$ has
the required eigenvalues for every $\theta$.
\end{proof}

\section{Proof of Theorem~\ref{main}}\label{proofmain}

Fix $W,a,\delta,A_*$ as in Lemma~\ref{frame}. We first make the
profile constant at infinity. This can be done independently in the
two characteristic coordinates, by Lemma~\ref{char}.

\topic{The datum and the solution}
Choose $\eta\in C^\infty_c((-3,3),[0,1])$ equal to $1$ on $[-2,2]$.
Put
\[
 f(y)=\eta(y)y+4(1-\eta(y)),\qquad b=P(4,4)=c(\delta\log4).
\]
For $s=1-t$ set
\begin{equation}\label{solution}
 \begin{gathered}
 \alpha=f(s+x),\qquad \beta=f(s-x),\\
 U(t,x)=P(\alpha,\beta)-b,\qquad A(u)=A_*(u+b),\qquad U_0=U(0,\cdot).
 \end{gathered}
\end{equation}

We check the domain of $P$. For $s\ge0$, if both $s\pm x$ belong
to $[-3,3]$, then $\alpha+\beta\ge 2s$, since $f(y)\ge y$ there.
Otherwise one value is $4$ and the other is at least $-3$.
Moreover one of the arguments of $f$ is $s+|x|$, so
\begin{equation}\label{avoid}
 |Z(\alpha,\beta)|^2=\tfrac12(\alpha^2+\beta^2)
 \ \ge\ \tfrac12\min(s+|x|,4)^2 .
\end{equation}
Thus $Z$ belongs to the closed right half-plane and vanishes only at
$s=x=0$. Since $\pi/2<\theta_0<a/\delta$, the sector and the
reflection formula remain valid on an open neighborhood of each
nonzero point of the imaginary axis. By Lemma~\ref{char},
\eqref{solution} extends the solution smoothly across $t=1$ at every $x\ne0$.

For $0<s\le1$ the range of $U$ lies in $\mathcal S-b$.
If $|x|\ge4$, both values of $f$ are $4$ and $U=0$.
This proves the assertions about the amplitude, the support and the
datum. Lemma~\ref{char} gives the equation, including in the regions
where $f$ is constant.

\topic{The singularity}
For $|x|\le1$ and $0<s\le1$, the two arguments of $f$ lie in
$[-2,2]$. Hence
\begin{equation}\label{core}
 U(t,x)=\Phi(s,x)-b,\qquad
 |U_x(t,x)|=\frac{\delta h(p,q)}{\sqrt{s^2+x^2}} .
\end{equation}
In particular
\begin{equation}\label{center}
 U(t,0)=c(\delta\log s)-b,\qquad |U_x(t,0)|=\delta/s .
\end{equation}
Along $x=0$ the cluster set is the circle $c(\T)-b$. This excludes
even a continuous extension at $(1,0)$.

As $(t,x)\to(1,0)$ with $t<1$, the cluster set is the whole
annulus $\mathcal S-b$. Indeed, every value with $|q|<\delta\pi/2$
is taken by the translated profile at some $(s,x)$ with $s>0$,
and hence at $(\rho^k s,\rho^k x)$ for all $k\ge0$, by
\eqref{dilation}. For large $k$ these points are in the region of
\eqref{core}. The two boundary circles follow by closedness of the
cluster set. The reverse inclusion follows from the range bound.

On $1\le|x|\le4$ the derivative stays bounded by smoothness on a compact
set up to $t=1$. On $|x|\le1$, \eqref{iso} and \eqref{core} give
$|U_x|\asymp(s+|x|)^{-1}$ uniformly. Now
\[
 \int_0^1\frac{dx}{(s+x)^p}=
 \begin{cases}
  \log((1+s)/s),&p=1,\\[2pt]
  \bigl(s^{1-p}-(1+s)^{1-p}\bigr)/(p-1),&p>1.
 \end{cases}
\]
This proves \eqref{rates} for finite $p$. The case $p=\infty$ follows
at once from \eqref{core} and \eqref{center}.

\topic{Uniqueness and lifetime}
Let $\widetilde U$ be a second classical solution with the same datum,
defined up to time $T<1$. Its difference $D=\widetilde U-U$ satisfies
\[
 D_t+A(\widetilde U)D_x=(A(U)-A(\widetilde U))U_x .
\]
On any compact trapezoid $0\le t\le T$, $|x-x_0|\le R+2(T-t)$,
$R>0$, put $e=|D|^2$, $j=D^t A(\widetilde U)D$. By symmetry,
\[
 e_t+j_x
 =2D^t(A(U)-A(\widetilde U))U_x+D^t\partial_x(A(\widetilde U))D
 \le C e,\qquad |j|\le2e .
\]
Here $C$ is finite by compactness. In differentiating the integral
of $e$ over a horizontal section, the endpoint terms are
$-2e-j$ on the right and $-2e+j$ on the left. Both are nonpositive.
The integral is therefore zero by Gronwall's inequality.
Since $x_0,R$ are arbitrary, the solutions agree. By \eqref{center}
no solution with this datum can reach $t=1$. This proves the theorem.
\hfill$\square$

\begin{remark}[Prescribing the speeds]\label{speeds}
Given $\lambda_1<\lambda_2<\lambda_3$, put
$m=(\lambda_1+\lambda_2)/2$ and $d=(\lambda_2-\lambda_1)/2$.
The spectral projection $\Pi=(A^2-I)/3$ onto the eigenspace of
speed $2$ annihilates $U_x$, which is tangent to $\mathcal S-b$.
Set
\[
 \widehat A=mI+dA+(\lambda_3-m-2d)\Pi,\qquad
 \widehat U(t,x)=U\bigl(t,(x-mt)/d\bigr).
\]
The three speeds are now $\lambda_1,\lambda_2,\lambda_3$. In the
equation for $\widehat U$ the two terms in $m$ cancel and the term
in $\Pi$ vanishes. The support lies in $[mt-4d,mt+4d]$, the singular
point is $(1,m)$, and $\widehat U(t,mt)=U(t,0)$. Also
$\|\widehat U_x(t)\|_p=d^{1/p-1}\|U_x(t)\|_p$ by change of variables.
The uniqueness argument applies with side speeds
$\pm\max_i|\lambda_i|$.
\end{remark}

\topic{Two closed integral curves}
For $\epsilon=\pm1$ let $q_\epsilon=\epsilon\delta\pi/4$.
By \eqref{reflection}, $W_p(p,q_\epsilon)$ is an eigenvector of
speed $\epsilon$. The characteristic $x=\epsilon(1-t)$ has speed
$-\epsilon$. Along it the state
\[
 U(t,\epsilon s)=W\bigl(\delta\log(\sqrt2\,s),q_\epsilon\bigr)-b
\]
goes infinitely often around the corresponding closed integral curve.
At each fixed $0<t<1$ the state on the nearby line
$x=\epsilon s+y$ has transverse coordinate
$q(t,y)=\delta\arctan(\epsilon+y/s)$. Thus
$\partial_y q(t,0)=\delta/(2s)$, although the distance between the
characteristics is constant.

\section{Two speeds}\label{two}

We give the estimate which prevents this phenomenon in the plane.
The transport identity behind it also applies to eigenspaces of higher
dimension. For the diagonal two-component case compare \cite{KT}.

\begin{lemma}\label{transport}
Let $A$ be smooth and pointwise diagonalizable on an open subset of $\R^n$,
with exactly two smooth real eigenvalues $\lambda_1<\lambda_2$.
Write $E_i=\ker(A-\lambda_i I)$, $\gamma=\lambda_2-\lambda_1$ and
suppose $D\lambda_i|_{E_i}=0$ for $i=1,2$.
For $i\ne j$, let $w_j$ be a scalar- or vector-valued $C^1$ function
of the state such that $Dw_j|_{E_i}=0$. For any classical solution
of \eqref{cauchy},
\begin{equation}\label{weighted}
 \gamma(U)\,\partial_x w_j(U)
 \quad\text{is constant along every characteristic of speed }\lambda_j(U).
\end{equation}
\end{lemma}

\begin{proof}
Put $D_j=\partial_t+\lambda_j(U)\partial_x$ and write
$U_x=v_i+v_j$, $v_k\in E_k(U)$. Then
$D_jU=(\lambda_j-\lambda_i)v_i$. Consequently
\[
 D_j w_j(U)=0,\qquad D_j\lambda_i(U)=0,\qquad
 D_j\lambda_j(U)=(\lambda_j-\lambda_i)\partial_x\lambda_j(U).
\]
For either choice of $j$ this gives
$D_j\gamma(U)=\gamma(U)\partial_x\lambda_j(U)$.

Let $X(t,a)$ be the $j$-characteristic with $X(t_0,a)=a$.
Since $\partial_t X_a=(\partial_x\lambda_j(U))(t,X)X_a$, we obtain
\begin{equation}\label{jac}
 X_a(t,a)=\frac{\gamma(U(t,X(t,a)))}{\gamma(U(t_0,a))}.
\end{equation}
Differentiate $w_j(U(t,X(t,a)))=w_j(U(t_0,a))$ with respect to $a$
and substitute \eqref{jac}. This proves \eqref{weighted} using only
first derivatives of the solution.
\end{proof}

Suppose the range of $U$ lies in a compact set $K$ in the state
domain. Suppose also that $w_1,w_2$ as above exist near $K$ and
that $D(w_1,w_2)$ is injective on each tangent space over $K$.
By compactness there are $0<m\le M$ such that, for $u\in K$,
\[
 m|v|\le\max_{j=1,2}\gamma(u)|Dw_j(u)v|\le M|v|.
\]
The speeds are bounded on $K$, so both characteristics through
$(t,x)$ reach $t=0$. Indeed they stay in a compact rectangle up to that
time, where the characteristic equations have $C^1$ coefficients.
Applying \eqref{weighted} at their respective feet gives
\begin{equation}\label{bound}
 \|U_x(t)\|_\infty\le (M/m)\|U_0'\|_\infty .
\end{equation}
There is no need for $(w_1,w_2)$ to be one-to-one.

\begin{proposition}\label{plane}
Let $A$ be smooth and strictly hyperbolic on all of $\R^2$, with
both fields linearly degenerate. Every classical solution of
\eqref{cauchy} with values in a compact set $K$ satisfies
\[
 \|U_x(t)\|_\infty\le C(K,A)\|U'_0\|_\infty
\]
throughout its interval of existence.
\end{proposition}

\begin{proof}
Enclose $K$ in a bounded open disk $D$. Both eigenline fields are
smooth on a neighborhood of $\overline D$. By the planar
first-integral theorem in \cite[Definition~1 and Corollary~1]{Weiner},
each has a first integral on $D$ with nowhere vanishing differential.
Here $D$ is simply connected and its closure is compact in the domain
of the fields. Choose $w_1$ for $E_2$ and $w_2$ for $E_1$. The kernels
of $Dw_1,Dw_2$ are the two distinct lines. Apply \eqref{bound}.
\end{proof}

A scalar linearly degenerate equation on $\R$ has constant speed.
Thus three is the least number of unknowns for the phenomenon of
Theorem~\ref{main} on a full Euclidean state space.

\topic{The punctured plane}
Take $W(p,q)=e^q(\cos p,\sin p)$, $q\in\R$. In the orthonormal
frame $e^{-q}[W_p,W_q]$ use the upper block of $M(q/\delta)$.
Since $q=\log|u|$, this defines a smooth symmetric matrix $A(u)$ on
$\R^2\setminus\{0\}$ with speeds $\pm1$. By \eqref{partials} the
uncut profile $\Phi(1-t,x)$ is a solution. It stays in
$e^{-\delta\pi/2}\le |u|\le e^{\delta\pi/2}$, yet its spatial
derivative has length $\delta/(1-t)$ at $x=0$. A quarter turn $J$
rotates the frame by a quarter turn and leaves $q$ fixed. Hence
$A(Ju)=JA(u)J^t=-A(u)$, since the matrix is symmetric and traceless.
As $\|A(u)\|_{\mathrm{op}}=1$, no continuous extension to $0$ exists.

\section{Conservation variables}\label{conservation}

A scalar density $B$ and its flux $G$ satisfy $DG=DB\,A$. This
identity gives $\partial_t B(U)+\partial_x G(U)=0$. We first require
both functions to be single-valued near the whole annulus.

\begin{proposition}\label{obstruction}
Let $A$ be as in \eqref{solution}. If $B,G$ are $C^2$ on an open
neighborhood of $\mathcal S-b$ and $DG=DB\,A$ there, both are
constant on $\mathcal S-b$. No collection of such densities gives
a locally invertible change of variables along the annulus.
The Hessian of $B$ is nowhere positive definite on it.
\end{proposition}

\begin{proof}
Use the uncut profile $Q(\alpha,\beta)=P(\alpha,\beta)-b$ on the
half-plane $\alpha+\beta>0$. By Lemma~\ref{char},
\[
 \partial_\beta\bigl((B+G)\circ Q\bigr)=0,\qquad
 \partial_\alpha\bigl((B-G)\circ Q\bigr)=0.
\]
The sections by coordinate lines are intervals. Thus
\[
 (B+G)\circ Q=f(\alpha),\qquad (B-G)\circ Q=g(\beta)
\]
for continuous functions $f,g$ on \emph{all} of $\R$. Indeed, each
can be read off on the line $\alpha+\beta=1$. By \eqref{dilation},
\[
 f(\rho\alpha)=f(\alpha),\qquad g(\rho\beta)=g(\beta).
\]
Iteration and continuity at zero give $f\equiv f(0)$ and $g\equiv g(0)$.
As the image of $Q$ is dense in $\mathcal S-b$, both $B$ and $G$
are constant on the closed annulus. Any collection of these densities
therefore identifies all points of every small patch of the annulus.

Now apply $\partial_p^2+\partial_q^2$ to $B(W(p,q)-b)$ in the
interior of the annulus. Harmonicity of $W$ gives
\[
 D^2B(W-b)[W_p,W_p]+D^2B(W-b)[W_q,W_q]=0 .
\]
The identity extends to the boundary by continuity. Both tangent
vectors are nonzero, proving the last assertion.
\end{proof}

\topic{The original variables}
There is a local obstruction to writing $A$ itself as a Jacobian.
Suppose $A=D\mathcal F$ near $c(p_0)-b$ and put $L=\mathcal F(W-b)$.
By \eqref{reflection},
\[
 \begin{aligned}
 L_p&=\sin(2q/\delta)W_p+\cos(2q/\delta)W_q,\\
 L_q&=\cos(2q/\delta)W_p-\sin(2q/\delta)W_q .
 \end{aligned}
\]
At $(p_0,0)$ equality of mixed derivatives gives
$(2/\delta)W_p+W_{qq}=W_{pp}$. By \eqref{middle} this says
$c'(p_0)=\delta c''(p_0)=-\delta c(p_0)$, which is impossible.
This calculation concerns the original variables. Proposition~\ref{obstruction}
concerns changes of variables defined near the entire annulus.

\needspace{15\baselineskip}
\topic{Two speeds in conservation form}
In this case the flux supplies the first integrals needed in
\S\ref{two}, in any dimension.

\begin{proposition}\label{law}
Under the hypotheses on $A$ in Lemma~\ref{transport}, suppose
$A=D\mathcal F$ for a smooth flux on the state domain. Then
$\|U_x(t)\|_\infty\le C(K,A)\|U'_0\|_\infty$ for every classical
solution of \eqref{cauchy} with range in a compact subset $K$ of
that domain.
\end{proposition}

\begin{proof}
For $i=1,2$ put $G_i(u)=(\lambda_i(u),\mathcal F(u)-\lambda_i(u)u)$.
Then
\[
 DG_i(u)v=\bigl(D\lambda_i(u)v,\,
 (A(u)-\lambda_i(u)I)v-(D\lambda_i(u)v)u\bigr).
\]
If $DG_i(u)v=0$, the first component gives $D\lambda_i(u)v=0$
and the second gives $v\in E_i(u)$. The converse follows by linear
degeneracy. Hence $\ker DG_i=E_i$.
Thus $w_1=G_2$ and $w_2=G_1$ satisfy the hypotheses of \eqref{bound}.
Their differentials depend only on $A$ and its eigenvalues.
\end{proof}

\section*{Use of artificial intelligence}
The author used ChatGPT (OpenAI) to revise the exposition throughout
the paper, prepare Figure~\ref{rays}, compare the statements in \S1
with the work of Li and Qu, and check the proofs in
\S\S\ref{profile}--\ref{conservation}. ChatGPT also helped develop
the explicit contraction of the frame in Lemma~\ref{frame},
the description of the cluster set in \S\ref{proofmain},
the spectral projection argument in Remark~\ref{speeds}, and
the proof of Proposition~\ref{obstruction} by discrete scaling.
It assisted with the Lean formalization of an earlier version.
The author takes full responsibility for the mathematics and for
the account of its relation to previous work.

\end{document}